\documentclass[10pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem{numremark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem*{thmrestated}{Theorem~\ref{thm:universal} (restated)}
\title{State complexity of rare-switching tracking:\\universal bounds and sharp counter tradeoffs}
\author{Samuil Petkov\\
Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL,\\
Paris, France\\
\texttt{samuil.petkov@phys.ens.psl.eu}}
\date{1 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the number of internal states required to track a symmetric
binary Markov signal observed through a fixed binary symmetric channel.
For homogeneous recursive controllers with independent private
randomization, a posterior-covering converse gives the sharp leading
state coefficient in the iterated nearly-Bayes-optimal limit, uniformly
over controller kernels and stationary recurrent mixtures. At a fixed
relative excess error, we also determine the exact leading coefficient
within symmetric observation-driven birth--death counters with a
prescribed sign decoder. Their acceptance probabilities may vary across
states and tend to zero with the switching probability. A stationary
flow argument links a confidence barrier to actual switch-time mass,
and a discounted passage estimate controls repeated switching.
For general MAP-decoded controllers, a point certificate for the same
posterior covers shows that this counter coefficient is optimal at every
fixed relative excess above an explicit threshold depending only on the
channel; below that threshold the general frontier remains open, and the
gap is narrowed. State cardinality is the resource; no thermodynamic work claim is made.
\end{abstract}



\section{Introduction and results}
Limited memory constrains both the confidence accumulated from noisy
observations and the speed of adapting after a change. We quantify this
tradeoff for a binary signal in the rare-switching regime. The model
counts internal controller states rather than an observation window or
an uncounted real posterior. Independent private coins are allowed, but
an external clock and access to the past observation record are not.

Finite-state randomized inference has classical foundations in
Hellman--Cover~\cite{HC1970}. Bounded-memory decisions in changing
environments were studied by Monte--Said~\cite{MS2014} and
Chatterjee--Guryev--Hu~\cite{CGH2022}. The rare-transition causal Bayes
error scale is classical~\cite{KZ1996,NOW2005}. We retain those results
as antecedents and state our conclusions with their precise controller
and limit quantifiers. The proof below also explains the stationary
reset translation of the classical static bound. 

\paragraph{Related work on finite-memory testing and estimation.}
Cover~\cite{C1969} studied hypothesis testing with statistics taking
finitely many values. Hellman and Cover~\cite{HC1970} analysed hypothesis
testing by a finite-state, possibly randomized, automaton for a static
hypothesis; their bound is the source of the reset converse in
Appendix~\ref{app:classical}. Hellman and Cover~\cite{HC1971} quantified the memory saved by
randomization, and Hellman~\cite{H1972} studied the effect of randomization on
finite-memory decision schemes further. Wilson~\cite{W2014} studied
optimal finite-state memory in a two-state decision problem as a source
of biases in information processing. The survey of Berg, Ordentlich and
Shayevitz~\cite{BOS2024} reviews inference under memory constraints,
covering hypothesis testing, parameter estimation, and distribution
property testing and estimation. Those works concern a fixed
hypothesis or parameter, with memory measured against asymptotic error.
Here the hidden signal switches at a vanishing rate, and the
comparison is with the causal Bayes error.

\subsection{Model and conventions}
A stationary fair hidden bit switches at each discrete update with
probability $r\in(0,1/2)$. Observations are conditionally independent
through a binary symmetric channel of error $\eta\in(0,1/2)$. A
homogeneous recursive device updates from its stored state and the
current observation, using independent private randomization. Its
decision is made after that update. Let $e_m(r,\eta)$ be the infimum
of stationary MAP error over all such kernels with at most $m$ states
and all their stationary joint laws, including recurrent mixtures.
Let $e_B$ be full causal Bayes error, and put
\[
 m_\epsilon(r,\eta)=\min\{m:e_m(r,\eta)\le(1+\epsilon)e_B(r,\eta)\}.
\]
\[
 \begin{gathered}
 p=1-\eta,\quad q=\eta,\quad R=p/q,\quad a=\log R,\\
 D=(p-q)a,\qquad L=\log(1/r).
 \end{gathered}
\]
An empty minimum is infinite. All logarithms are natural, and time is
counted in observation updates. Unless explicitly varied, $\eta$ is fixed.

\begin{theorem}[Universal nearly-Bayes state coefficient]\label{thm:universal}
For the controller class just defined,
\[
 \lim_{\epsilon\downarrow0}\liminf_{r\downarrow0}\frac{m_\epsilon}L
 =\lim_{\epsilon\downarrow0}\limsup_{r\downarrow0}\frac{m_\epsilon}L
 =\frac2a.
\]
No inner limit at every fixed $\epsilon$, diagonal $\epsilon(r)$, or
uniform limit as $\eta\to1/2$ is asserted.
\end{theorem}

Our second result concerns the symmetric nearest-neighbor counters
defined in Section~\ref{sec:sign-counters}. Their stored state is an
integer in $\{-n,\ldots,n\}$. Every move is driven by the current
observation and accepted with a probability in $(0,1]$ that depends on the
state and on the direction of the move.
These probabilities may depend on $r$ and approach zero. Nonzero states
are decoded by sign, with a fixed tie convention at zero. This decoder
need not coincide with stationary MAP decoding. Write
$m_\epsilon^{\rm BD}$ for the least cardinality in this prescribed class
attaining error at most $(1+\epsilon)e_B$.

\begin{theorem}[Sharp fixed-tolerance frontier for sign-decoded counters]\label{thm:counter}
For each fixed $\epsilon>0$,
\[
 \lim_{r\downarrow0}\frac{m_\epsilon^{\rm BD}}L=\frac2{b_\epsilon},
 \qquad b_\epsilon\bigl(p(p/q)e^{-b_\epsilon}-q\bigr)
       =\frac D{1+\epsilon},\qquad a<b_\epsilon<2a.
\]
This theorem optimizes over inhomogeneous acceptance profiles in the
specified architecture. It does not identify the general MAP frontier.
\end{theorem}

Our third result returns to the general controller class. Put
$\Gamma(b)=b(pRe^{-b}-q)$, so that $b_\epsilon$ above is the root of
$\Gamma(b_\epsilon)=D/(1+\epsilon)$ in $(a,2a)$.

\begin{theorem}[General fixed-tolerance frontier above a channel threshold]\label{thm:general-fixed}
Let $\zeta_\eta\in(0,a)$ be the unique root of $\zeta+e^{\zeta-a}=1$, and put
\[
 1+\epsilon_\eta^*=\frac{D(1-\zeta_\eta)}{q\zeta_\eta(a+\zeta_\eta)},
 \qquad
 \varkappa_\eta=\frac{D(1-\zeta_\eta)}{q\zeta_\eta^2}.
\]
Then $\epsilon_\eta^*>0$, and for the general controller class:
\begin{enumerate}
\item[(i)] for every fixed $\epsilon\ge\epsilon_\eta^*$,
\[
 \lim_{r\downarrow0}\frac{m_\epsilon}L=\frac2{b_\epsilon};
\]
\item[(ii)] for every fixed $0<\epsilon<\epsilon_\eta^*$,
\[
 \liminf_{r\downarrow0}\frac{m_\epsilon}L\ge
 \frac{2(\varkappa_\eta-1-\epsilon)}{a\varkappa_\eta}.
\]
\end{enumerate}
\end{theorem}
For instance $\epsilon_\eta^*\approx0.86,\,0.67,\,0.53,\,0.43$ for
$\eta=0.1,\,0.2,\,0.3,\,0.4$. The lower bound in (ii) is combined with the
earlier ones in Section~\ref{sec:fixed-tol}; a gap remains only for
$0<\epsilon<\epsilon_\eta^*$.

The universal converse charges coverage of two posterior-confidence
regions. The restricted converse additionally uses stationary edge flow
to locate a large likelihood barrier before almost all the switch-time
mass. Sharp passage estimates then match the constant-profile counter
construction. For Theorem~\ref{thm:general-fixed}, the same two covers are
tested at a single point in each wide gap between centers instead of
being integrated; each center is charged by at most one test point,
and the resulting cost per gap is exactly that of the constant-acceptance
counter. Full proofs follow; the classical reset and fixed-parameter
geometric-horizon translations are included in an appendix.

\section{Posterior-covering converse}
\label{sec:cover}
Write $p=1-\eta$, $q=\eta$, $a=\log(p/q)$, $D=(p-q)a$ and $\rho=1-2r$. Let $A<B<-a$, $H=B-A$, and $t_*=(1+e^{-A})^{-1}>r$.
\begin{lemma}[Posterior-covering inequality]\label{lem:cover}
For a stationary device of error $e$, suppose
\[
c=1-2e-\frac{2e}{t_*-r}>0.
\]
Then every device with at most $m$ states satisfies
\[
\frac{2D}{r}(r+\rho e)
\ge 2cH+c(m+2)\psi\left(\left[\frac{2H}{m+2}-a\right]_+\right),
\qquad \psi(x)=e^x-1-x.
\]
This includes arbitrary randomization probabilities and stationary mixtures.
\end{lemma}
\begin{proof}

\step{Posterior contraction and observation gain.}
For occupied memory states put $\pi_i=\Pr(Y=i)$, $\theta_i=\Pr(S=1\mid Y=i)$, $v_i=r+\rho\theta_i$, and $z_i=\operatorname{logit}v_i$. Let $U$ be the posterior after the new observation but before memory compression. Independent private randomness implies
\[
\Pr(S_t=1\mid Y_t)=\mathbb E[U\mid Y_t].
\]
Jensen and stationarity apply to every convex call function $(x-t)_+$. For one binary observation its exact gain is
\[
\mathbb E[(U-t)_+\mid v]-(v-t)_+
=v(1-t)k(\operatorname{logit}v-\operatorname{logit}t),
\]
where
\[
k(s)=
\begin{cases}
p-qe^{-s},&-a\le s\le0,\\
pe^{-s}-q,&0\le s\le a,\\
0,&|s|>a.
\end{cases}
\qquad \int_{\mathbb R}k=D.
\]
For $r<t<1/2$, states with $\theta_i\ge1/2$ contribute in total $r\sum_{\theta_i\ge1/2}\pi_i(2\theta_i-1)=r(1/2-e)$ to the switching loss of the call function, since $\sum_i\pi_i\theta_i=1/2$. Any adverse contribution requires $\theta_i>t-r$ and has magnitude at most $r$ per unit mass. Their mass is at most $e/(t-r)$. The total switching loss is therefore at least
\[
r\left(\frac12-e-\frac{e}{t-r}\right).
\]

\step{Two covers and their area budget.}
Define globally truncated functions
\[
F_-(x)=\frac2r\sum_{z_i<0}\pi_i v_i k(z_i-x),\qquad
F_+(x)=\frac2r\sum_{z_i>0}\pi_i(1-v_i)k(-z_i-x).
\]
For $x\in[A,B]$, the omitted centers cannot contribute because $B<-a$. Combining posterior contraction, gain and switching loss gives $F_\pm(x)\ge c$. Exchanging the hidden labels proves the plus statement. Their total area obeys
\[
\int_{\mathbb R}(F_-+F_+)
\le \frac{2D}{r}\sum_i\pi_i\min(v_i,1-v_i)
=\frac{2D}{r}(r+\rho e).
\]

\step{Gap penalty.}
For a positive kernel sum $F\ge c$ on $[A,B]$, insert the endpoints as zero-weight fictitious centers and split at actual internal centers. In a center-free gap $(\ell,u)$ of length $h>a$, every left center has expired once $x>\ell+a$. All active terms then have the form $w_j(pe^{x-z_j}-q)$, so $F'\ge F$ almost everywhere. Continuity at support entrances gives
\[
F(x)\ge c e^{x-(\ell+a)},\qquad \ell+a\le x\le u,
\]
and hence the excess area over this gap is at least $c\psi((h-a)_+)$. For $h\le a$ the excess is nonnegative.

Each occupied memory-state index contributes to at most one cover. Thus the combined number of internal centers, counted separately within each cover, is at most $m$; reflected coordinate values may coincide. Their combined gap count $g$ is at most $m+2$, and their combined interval lengths are $2H$. Convexity of $\psi$ yields excess area at least
\[
cg\,\psi\left(\left[\frac{2H}{g}-a\right]_+\right).
\]
This expression decreases with $g$: where its argument is positive, its derivative after removing $c$ is $e^x(1-x-a)+a-1\le0$ for $x\ge0$. Substituting $g\le m+2$ and the total-area budget proves the lemma.
\end{proof}

\begin{corollary}\label{cor:quad}
Under the hypotheses of Lemma~\ref{lem:cover},
\begin{equation}
\frac{2D}{r}(r+\rho e)
\ge 2cH+\frac{c}{2(m+2)}[2H-a(m+2)]_+^2.
\label{eq:quadratic-cover}
\end{equation}
\end{corollary}
\begin{proof}
Since $\psi(x)\ge x^2/2$ for $x\ge0$, the claim follows from Lemma~\ref{lem:cover}.
\end{proof}

\section{A causal counter witness with controlled adaptation}
Put $d=p-q>0$ and $L=\log(1/r)$. Use the ordinary saturating counter on $\{-n,\ldots,n\}$: add the current observation's sign and suppress moves beyond the endpoints. Define
\[
h_+(i)=\mathbf1_{\{i<0\}}+\tfrac12\mathbf1_{\{i=0\}},\qquad h_-=1-h_+,
\]
where $+$ denotes hidden state $1$. Its stationary sign-rule error $e_{\rm s}=\mathbb E h_{S_t}(Y_t)$ bounds the optimal error $e(K)$ from above; the half-loss at zero adds no memory state.

\begin{proposition}\label{prop:counter}
With $n=\lceil L/a\rceil$ the saturating counter has $m=2\lceil L/a\rceil+1$ states and, as $r\downarrow0$ with $\eta$ fixed, $e(K)\le rL/D+O_\eta(r)$. Moreover it has a stationary realization that is a function of past observations alone, so that $e_B\le e(K)$.
\end{proposition}
\begin{proof}

Hold the hidden state at $+$. The resulting kernel $P_+$ has invariant weights proportional to $R^i$. Its invariant sign error therefore satisfies
\[
e_0\le C_0R^{-n},\qquad C_0=\frac12+\frac1{R-1}.
\]
For the first hitting time $T_n$ of $n$, define
\[
G_+(y)=\mathbb E_y^+\sum_{k<T_n}(h_+(Y_k)-e_0),\qquad G_+(n)=0.
\]
First-step conditioning gives $(I-P_+)G_+=h_+-e_0$ away from $n$. The invariant mean of both sides is zero, so the residual also vanishes at $n$, whose invariant mass is positive. Define $G_-$ by reflection.

Before hitting $n$, the counter's drift is at least $d$. Stopping at $T_n\wedge N$ gives $d\mathbb E_y(T_n\wedge N)\le n-y\le2n$. Monotone convergence yields $\mathbb E_yT_n\le2n/d$ and hence
\[
G_s(y)\ge-2ne_0/d.
\]
From a negative state, reaching zero takes expected time at most $n/d$. Starting nonnegative, couple the counter before $T_n$ above a walk $W$ started at zero with increments $+1,-1$ of probabilities $p,q$. The lower reflecting boundary only increases its increments. Thus its subsequent wrong-side occupation is bounded by
\[
\sum_{k\ge0}\Pr(W_k\le0)
\le\sum_{k\ge0}\mathbb E e^{-aW_k/2}
=\frac1{1-2\sqrt{pq}}=:C.
\]
The denominator is positive because $p\ne q$. Dropping the nonpositive centering reward gives the uniform upper bound
\begin{equation}
-2ne_0/d\le G_s(y)\le n/d+C.
\label{eq:poisson-bounds}
\end{equation}

The actual update law and joint stationarity imply exactly
\[
\begin{aligned}
\mathbb E h_{S_t}(Y_{t-1})-e_0
&=\mathbb E[G_{S_t}(Y_{t-1})-G_{S_t}(Y_t)]\\
&=r\mathbb E[G_{-S}(Y)-G_S(Y)].
\end{aligned}
\]
Indeed, stationarity replaces the second expectation by $\mathbb E G_{S_{t-1}}(Y_{t-1})$, and the switch probability is $r$ conditional on the preceding joint state. As $h_-=1-h_+$, the left error is $r+\rho e_{\rm s}$. Applying \eqref{eq:poisson-bounds} gives
\[
e(K)\le e_{\rm s}\le
\frac{e_0+r(n/d+C-1+2ne_0/d)}{\rho}.
\]
Choose $n=\lceil L/a\rceil$, so $e_0\le C_0r$. Then
\begin{equation}
m=2\lceil L/a\rceil+1,\qquad
e(K)\le\frac{rL}{D}+O_\eta(r).
\label{eq:counter-upper}
\end{equation}

\step{No initial side channel.}
A block of $2n$ positive observations sends every initial counter state to $n$. Conditional on the complete hidden path, disjoint such blocks are independent and each has probability at least $q^{2n}>0$. Almost surely a coalescing block exists in the infinite past. Pulling the counter forward from that block defines a stationary counter state measurable from past observations alone. Consequently $e_B\le e(K)$ for this witness; no correlated initialization is used as additional information.
\end{proof}

\section{Stationary causal posterior and the Bayes scale}
On the two-sided stationary hidden Markov model set
\[
\mathcal F_t=\sigma(O_s:s\le t),\qquad
\Theta_t=\Pr(S_t=1\mid\mathcal F_t),\qquad
e_B=\mathbb E\min(\Theta_t,1-\Theta_t).
\]
\begin{proposition}[Bayes scale]\label{prop:bayes}
As $r\downarrow0$ with $\eta$ fixed, $e_B(r,\eta)\sim rL/D$.
\end{proposition}
\begin{proof}
Finite-history conditional probabilities converge to $\Theta_t$ by martingale convergence, and their risks converge since the loss is bounded and continuous. The law of $\Theta_t$ is stationary, has mean $1/2$, and is invariant under prediction $V_t=r+\rho\Theta_{t-1}$ followed by the current BSC update.

The convex-call stationarity comparison therefore holds with equality before compression. The exact gain identity and switching-deficit estimate extend to integrals against the posterior law. Define the two globally truncated covers by replacing the finite sums above by these integrals. Nonnegative kernels permit Tonelli in their total-area bound. No finite-center count is used. Thus, for every band satisfying the earlier hypotheses,
\begin{equation}
\frac{2D}{r}(r+\rho e_B)\ge2cH,
\label{eq:full-filter-area}
\end{equation}
where $c$ is computed using $e_B$.

Fix $0<\kappa<1/2$ and take
\[
A=-(1-\kappa)L,\qquad B=-\kappa L,\qquad H=(1-2\kappa)L.
\]
By \eqref{eq:counter-upper}, $e_B=O_\eta(rL)$. Moreover
\[
t_* = \frac{r^{1-\kappa}}{1+r^{1-\kappa}},\qquad
\frac{e_B}{t_*-r}=O_\eta(r^\kappa L)\longrightarrow0.
\]
For fixed $\kappa$, eventually $A<B<-a$, $t_*>r$ and $c>0$, with $c\to1$. Divide \eqref{eq:full-filter-area} by $2L$, let $r\downarrow0$ first and then $\kappa\downarrow0$, and combine with the causal upper witness. This proves the classical benchmark directly:
\begin{equation}
e_B(r,\eta)\sim \frac{r\log(1/r)}{D}.
\label{eq:bayes-scale}
\end{equation}
\end{proof}
This Bayes scale is classical~\cite{KZ1996,NOW2005}.
\begin{corollary}\label{cor:upper}
For every fixed $\epsilon>0$, $m_\epsilon(r,\eta)$ is finite for all sufficiently small $r$ and
\[
\limsup_{r\downarrow0}\frac{m_\epsilon(r,\eta)}{L}\le\frac2a.
\]
\end{corollary}
\begin{proof}
This follows from \eqref{eq:counter-upper} and \eqref{eq:bayes-scale}.
\end{proof}

\section{The matched outer cardinality coefficient}
\begin{thmrestated}
For every fixed $\eta\in(0,1/2)$, over all devices and stationary laws in the declared model,
\[
\boxed{
\lim_{\epsilon\downarrow0}\liminf_{r\downarrow0}
\frac{m_\epsilon(r,\eta)}{\log(1/r)}
=\lim_{\epsilon\downarrow0}\limsup_{r\downarrow0}
\frac{m_\epsilon(r,\eta)}{\log(1/r)}
=\frac2{\log((1-\eta)/\eta)}.
}
\]
\end{thmrestated}

\begin{lemma}[Attainment]\label{lem:attain}
For every $m$, the infimum $e_m(r,\eta)$ over the permitted stationary pairs is attained.
\end{lemma}
\begin{proof}
Pad a device to exactly $m$ states. Its two stochastic update matrices range over a compact product of simplices. Joint laws $\mu$ range over another compact simplex, and $\mu P_K=\mu$ is closed because $P_K$ depends continuously on $K$. This feasible set is nonempty. The error $\sum_i\min\{\mu(0,i),\mu(1,i)\}$ is continuous, including zero-mass states. Thus the infimum $e_m$ over the permitted stationary pairs is attained. This gives no continuity assertion as $r\downarrow0$ and excludes no reducible kernel or stationary mixture.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal}]
Fix $\epsilon>0$ and $0<\kappa<1/2$. For sufficiently small $r$, choose an attained optimizer at $m=m_\epsilon$. Its error is at most $(1+\epsilon)e_B=O_\eta(rL)$. The same bands as above therefore have $c\to1$. Put $M_r=(m_\epsilon+2)/L$ and $h=1-2\kappa$. Dividing \eqref{eq:quadratic-cover} by $L$ yields
\[
\frac{2D(r+\rho e)}{rL}
\ge 2ch+\frac{c}{2M_r}(2h-aM_r)_+^2.
\]
The counter upper bound makes $M_r$ bounded. A subsequence with $M_r\to0$ is impossible: its right side diverges while its left side has limsup at most $2(1+\epsilon)$. For any positive subsequential limit $M$, first let $r\downarrow0$ along that subsequence and then $\kappa\downarrow0$. The result is
\[
(2-aM)_+^2\le4\epsilon M.
\]
Solving gives
\[
\frac{2}{a+\epsilon+\sqrt{\epsilon^2+2a\epsilon}}
\le\liminf_{r\downarrow0}\frac{m_\epsilon}{L}
\le\limsup_{r\downarrow0}\frac{m_\epsilon}{L}\le\frac2a.
\]
Only now send $\epsilon\downarrow0$; the bounds squeeze both outer envelopes to $2/a$, proving the theorem.
\end{proof}

\begin{remark}[Exact boundary of the conclusion]
The limit order is $\eta$ fixed, then $\epsilon,\kappa$ fixed, then $r\downarrow0$, then $\kappa\downarrow0$, and finally $\epsilon\downarrow0$. Neither an inner limit for every fixed $\epsilon>0$ nor a result on arbitrary diagonals $\epsilon=\epsilon(r)\downarrow0$ is asserted. There is no uniform conclusion as $\eta\to1/2$. At fixed excess error, Theorem~\ref{thm:general-fixed} identifies the frontier for $\epsilon\ge\epsilon_\eta^*$; it remains open for $0<\epsilon<\epsilon_\eta^*$.
\end{remark}

\section{An attainable fixed-excess-error upper curve}
The following construction gives an upper state coefficient at every fixed $\epsilon>0$. Section~\ref{sec:sign-counters} proves its optimality within the prescribed sign-decoded counter class, and Theorem~\ref{thm:general-fixed} proves its optimality among all controllers for $\epsilon\ge\epsilon_\eta^*$; for smaller $\epsilon$ the general MAP frontier remains open.

Fix $\lambda\in(q/p,1]$ and use states $-n,\ldots,n$. Follow each observation by a unit step in its sign, accepting with probability $\lambda$ if the current state has the opposite sign and with probability one otherwise. At zero always follow the observation; suppress steps beyond the endpoints. Acceptance coins are independent and private. Decode by sign, with an independent fair tie at zero. The stored integer is the entire internal state. Put
\[
\Lambda_+=R/\lambda,\quad \Lambda_-=\lambda R>1,\quad
g=\lambda p-q>0,\quad b=\log\Lambda_+.
\]
\begin{proposition}\label{prop:random-counter}
For fixed $\eta$ and $\lambda\in(q/p,1]$, with $n=\lceil L/b\rceil$, the counter has $m=2n+1$ states, admits a causal stationary realization (a function of past observations and independent private coins), and
\[
\frac mL\longrightarrow\frac2b,\qquad
e(K)\le\frac{rL}{bg}+O_{\eta,\lambda}(r),\qquad
\limsup_{r\downarrow0}\frac{e(K)}{e_B}\le\frac D{bg}.
\]
\end{proposition}
\begin{proof}
For the birth--death chain with the hidden state held at plus, the stationary weights satisfy $\pi_i/\pi_0=\Lambda_+^i$ and $\pi_{-i}/\pi_0=\Lambda_-^{-i}$ for $1\le i\le n$. Thus its sign error obeys
\[
e_0\le\left(\frac12+\frac1{\Lambda_--1}\right)\Lambda_+^{-n}.
\]
Write $h_+(i)=\mathbf1_{\{i<0\}}+\tfrac12\mathbf1_{\{i=0\}}$ and $h_-=1-h_+$. With $T_n$ the first hitting time of $n$ under the plus-fixed kernel $P_+$, define
\[
G_+(y)=\mathbb E_y^+\sum_{k<T_n}(h_+(Y_k)-e_0),\qquad G_+(n)=0,
\]
and define $G_-$ by reflection. Before $T_n$ the drift is at least $g$; stopping the position at $T_n\wedge N$ and then using monotone convergence gives $\mathbb E_yT_n\le2n/g$. The displayed expectation is therefore finite. First-step conditioning gives $(I-P_s)G_s=h_s-e_0$ away from the appropriate endpoint; averaging the residual under the fixed-sign invariant law proves the equation there also.

The hitting-time bound implies $G_s\ge-2ne_0/g$. From a negative state the expected time to zero is at most $n/g$. From a nonnegative start, until $T_n$, couple the plus-fixed device above an unrestricted walk started at zero with increment probabilities
\[
\Pr(\Delta W=1)=\lambda p,\qquad
\Pr(\Delta W=-1)=q,\qquad
\Pr(\Delta W=0)=1-\lambda p-q.
\]
Every device increment stochastically dominates this increment, including at zero and the lower endpoint; a common-uniform coupling preserves position domination. The upper reflecting boundary is excluded by stopping. For $z=\tfrac12\log(\lambda p/q)>0$,
\[
\sum_{k\ge0}\Pr(W_k\le0)
\le\sum_{k\ge0}\mathbb E e^{-zW_k}
=\frac1{(\sqrt{\lambda p}-\sqrt q)^2}=:C_\lambda.
\]
Dropping the nonpositive centering reward and then reflecting yields
\[
-2ne_0/g\le G_s(y)\le n/g+C_\lambda.
\]
For the actual post-observation stationary pair $(S,Y)$, the Poisson equation and stationarity give exactly
\[
r+\rho e_{\rm s}-e_0
=r\mathbb E[G_{-S}(Y)-G_S(Y)],
\]
by the same pre-/post-observation identity used above. Consequently
\begin{equation}
e(K)\le e_{\rm s}\le
\frac{e_0+r(n/g+C_\lambda-1+2ne_0/g)}{\rho}.
\label{eq:random-counter-bound}
\end{equation}
Choosing $n=\lceil L/b\rceil$ gives, for fixed $\eta,\lambda$,
\begin{equation}
\frac mL\longrightarrow\frac2b,\qquad
e(K)\le\frac{rL}{bg}+O_{\eta,\lambda}(r),\qquad
\limsup_{r\downarrow0}\frac{e(K)}{e_B}\le\frac D{bg}.
\label{eq:random-counter-asymptotic}
\end{equation}

\step{Causal stationary realization.}
A block of $2n$ positive observations whose independent acceptance uniforms are all at most $\lambda$ sends every initial state to $n$. Conditional on the complete hidden path, disjoint such blocks are independent, each with probability at least $(\eta\lambda)^{2n}>0$. Almost surely a coalescing block exists in the infinite past. Pulling forward from it defines the stationary device as a function of past observations and independent private coins. These coins convey no hidden-state information beyond observations, so the full causal Bayes risk lower-bounds this randomized device's error. No initial side channel or external clock is used.
\end{proof}

\begin{proposition}\label{prop:fixed-tol-upper}
For every fixed $\epsilon>0$ there is a unique $b_\epsilon\in(a,2a)$ with $b_\epsilon(pRe^{-b_\epsilon}-q)=D/(1+\epsilon)$, and $\limsup_{r\downarrow0}m_\epsilon(r,\eta)/L\le U_\epsilon:=2/b_\epsilon<2/a$.
\end{proposition}
\begin{proof}
For an explicit attainable curve, parameterize $\lambda=Re^{-b}$, $a\le b<2a$, and let
\[
\Gamma(b)=b(pRe^{-b}-q).
\]
Here $\Gamma(a)=D$, $\Gamma(2a)=0$, and $\Gamma$ is strictly decreasing on $[a,2a)$. Indeed $\Gamma'(a)=d-pa<0$, because $\log R>1-1/R=d/p$; for $b<1$, $\Gamma''(b)=pRe^{-b}(b-2)<0$, while for $b\ge1$ the formula $\Gamma'(b)=pRe^{-b}(1-b)-q$ is strictly negative directly. Thus each $\epsilon>0$ determines a unique $b_\epsilon\in(a,2a)$ by
\[
b_\epsilon(pRe^{-b_\epsilon}-q)=\frac D{1+\epsilon}.
\]
For every fixed $a\le b<b_\epsilon$, \eqref{eq:random-counter-asymptotic} has strict asymptotic slack relative to $1+\epsilon$, hence supplies a feasible device for all sufficiently small $r$. Taking the infimum over these fixed choices after taking the $r$-limsup proves
\begin{equation}
\limsup_{r\downarrow0}\frac{m_\epsilon(r,\eta)}L
\le U_\epsilon:=\frac2{b_\epsilon}<\frac2a.
\label{eq:fixed-tolerance-upper}
\end{equation}
Feasibility at the equality boundary is not assumed.
\end{proof}
\begin{remark}
Implicit differentiation gives
\[
b_\epsilon=a+\frac D{pa-d}\epsilon+O_\eta(\epsilon^2),\qquad
U_\epsilon=\frac2a-\frac{2d}{a(pa-d)}\epsilon+O_\eta(\epsilon^2).
\]
The universal covering inequality implies only the necessary condition
\[
\epsilon\ge(M/2)\psi([2/M-a]_+)
\]
for a finite positive subsequential coefficient $M$. Its quadratic consequence is
\[
M\ge\frac2{a+\epsilon+\sqrt{\epsilon^2+2a\epsilon}}
=\frac2a-\frac{2\sqrt2}{a^{3/2}}\sqrt\epsilon+O_a(\epsilon).
\]
The necessary square-root allowance and the attainable linear improvement do not match, so this integrated covering bound alone implies neither optimality of this randomized family nor existence of the fixed-$\epsilon$ inner limit. The point certificate of Section~\ref{sec:fixed-tol} removes the mismatch for $\epsilon\ge\epsilon_\eta^*$ (Theorem~\ref{thm:general-fixed}). Constants above are for fixed $\eta,\lambda$ and are not uniform as $\lambda\downarrow q/p$.
\end{remark}

\section{The fixed-tolerance frontier and its second outer endpoint}
\label{sec:fixed-tol}
The bounds in this section concern the general controller class. The exact restricted counter frontier is proved in Section~\ref{sec:sign-counters}. Set $a=\log R$, $p=1-\eta$, $q=\eta$, $d=p-q$,
$D=da$ and $L=\log(1/r)$.

\begin{proposition}\label{prop:floor}
For every fixed finite $\epsilon>0$ there is a constant $C_{\epsilon,\eta}$ such that, for all sufficiently small $r$, every feasible device satisfies $r+\rho e\le C_{\epsilon,\eta}rL$ and
\[
m\ge1+\frac{L-\log L-\log(2C_{\epsilon,\eta})}{a};
\]
in particular $\liminf_{r\downarrow0}m_\epsilon(r,\eta)/L\ge1/a$.
\end{proposition}
\begin{proof}
For every fixed finite $\epsilon>0$, feasibility implies
$r+\rho e\le C_{\epsilon,\eta}rL$ eventually. The Hellman--Cover reset
corollary therefore gives
\[
 R^{m-1}\ge\frac1{C_{\epsilon,\eta}rL}-1
 \ge\frac1{2C_{\epsilon,\eta}rL}
\]
once $C_{\epsilon,\eta}rL\le1/2$. Consequently
\[
 m\ge1+\frac{L-\log L-\log(2C_{\epsilon,\eta})}{a},\qquad
 \liminf_{r\downarrow0}\frac{m_\epsilon(r,\eta)}L\ge\frac1a.
\]
This is a corollary of the inherited converse, rather than a new mechanism.
\end{proof}

\begin{proposition}\label{prop:sandwich}
Let $\psi(z)=e^z-1-z$. For each $\epsilon>0$ the equation $\psi(z)/(a+z)=\epsilon$ has a unique root $z_\epsilon>0$, and, with $b_\epsilon\in(a,2a)$ as in Proposition~\ref{prop:fixed-tol-upper},
\begin{equation}\label{eq:frontier}
 \max\left\{\frac1a,\frac2{a+z_\epsilon}\right\}
 \le\liminf_{r\downarrow0}\frac{m_\epsilon}L
 \le\limsup_{r\downarrow0}\frac{m_\epsilon}L
 \le\frac2{b_\epsilon}.
\end{equation}
\end{proposition}
\begin{proof}
The function $z\mapsto\psi(z)/(a+z)$ vanishes at $z=0$ and tends to infinity. Its derivative has
numerator $(e^z-1)(a+z)-\psi(z)$, which vanishes at zero and has derivative
$e^z(a+z)>0$. Thus it is strictly increasing for $z>0$. Applying the
covering inequality (Lemma~\ref{lem:cover}) to every convergent subsequence of
$m_\epsilon/L$ yields the sandwich. Boundedness needed for subsequences follows from the counter upper bound.
The $b_\epsilon$ on the right is the root in $(a,2a)$ defined in Proposition~\ref{prop:fixed-tol-upper}.
\end{proof}

\paragraph{A point certificate for the posterior covers.}
The lower bound in \eqref{eq:frontier} integrates the covers and charges
only the growth of a cover across a gap. Testing the covers at one point
per wide gap gives a sharper bound. For $0\le h<2a$ put
\[
 \Upsilon(h)=\frac{D}{pRe^{-h}-q}=\frac{Dh}{\Gamma(h)}\quad(h>0),
\]
with $\Gamma$ as in Proposition~\ref{prop:fixed-tol-upper}; thus
$\Upsilon(a)=a$, and $\Upsilon(h)/h=D/\Gamma(h)$ is strictly increasing on
$[a,2a)$ and tends to infinity as $h\uparrow2a$. With $\zeta_\eta$ and
$\varkappa_\eta$ as in Theorem~\ref{thm:general-fixed}, set
$h_\eta=a+\zeta_\eta$ and
\[
 \Upsilon_*(h)=
 \begin{cases}
 0,&0\le h\le a,\\
 \varkappa_\eta(h-a),&a\le h\le h_\eta,\\
 \Upsilon(h),&h_\eta\le h<2a.
 \end{cases}
\]

\begin{lemma}\label{lem:upsilon}
$\Upsilon$ is strictly convex on $[0,2a)$. The number $\zeta_\eta\in(0,a)$ is
well defined, $\Upsilon(h_\eta)=\varkappa_\eta\zeta_\eta$ and
$\Upsilon'(h_\eta)=\varkappa_\eta$. Consequently $\Upsilon_*$ is convex and
continuous on $[0,2a)$, $\Upsilon_*(0)=0$, $\Upsilon_*\le\Upsilon$ on
$[a,2a)$, and $\Upsilon_*(h)/h$ vanishes on $(0,a]$ and is continuous and
strictly increasing on $[a,2a)$, tending to infinity as $h\uparrow2a$.
\end{lemma}
\begin{proof}
Write $y=pRe^{-h}$, so $y>q$ for $h<2a$ and $dy/dh=-y$. Then
$\Upsilon'=Dy/(y-q)^2$ and $\Upsilon''=Dy(y+q)/(y-q)^3>0$. The function
$\zeta\mapsto\zeta+e^{\zeta-a}-1$ is increasing, equals $e^{-a}-1<0$ at
$\zeta=0$ and $e^0+a-1=a>0$ at $\zeta=a$; hence $\zeta_\eta\in(0,a)$ is
unique. At $h_\eta$, since $e^{-a}=q/p$, the defining equation gives
$e^{-\zeta_\eta}=q/(p(1-\zeta_\eta))$, so $y=q/(1-\zeta_\eta)$ and
$y-q=q\zeta_\eta/(1-\zeta_\eta)$. Therefore
\[
 \Upsilon(h_\eta)=\frac{D(1-\zeta_\eta)}{q\zeta_\eta}=\varkappa_\eta\zeta_\eta,
 \qquad
 \Upsilon'(h_\eta)=\frac{D(1-\zeta_\eta)}{q\zeta_\eta^2}=\varkappa_\eta .
\]
Thus the middle piece of $\Upsilon_*$ is the tangent of $\Upsilon$ at
$h_\eta$, it passes through $(a,0)$, and the three pieces agree at $a$ and
$h_\eta$. Their slopes $0$, $\varkappa_\eta$ and $\Upsilon'(h)\ge\varkappa_\eta$
($h\ge h_\eta$) are nondecreasing, so $\Upsilon_*$ is convex; it lies
below $\Upsilon$ on $[a,h_\eta]$ because a convex function lies above its
tangents. Finally $\Upsilon_*(h)/h=\varkappa_\eta(1-a/h)$ is strictly
increasing on $[a,h_\eta]$, and $\Upsilon(h)/h=D/\Gamma(h)$ is strictly
increasing on $[h_\eta,2a)$ and tends to infinity, since $\Gamma$ is
strictly decreasing on $[a,2a)$ with $\Gamma(2a)=0$
(Proposition~\ref{prop:fixed-tol-upper}).
\end{proof}

\begin{lemma}[Point-certificate covering inequality]\label{lem:point}
Under the hypotheses of Lemma~\ref{lem:cover}, for each of the two covers
split $[A,B]$ at $A$, $B$ and the distinct positions of its centers lying
in $[A,B]$. Every resulting gap has length $h<2a$, in particular $2H/(m+2)<2a$, and
\[
 \frac{2D}{r}(r+\rho e)\ge c\sum_{\text{gaps with }h>a}\Upsilon(h)
 \ge c\,(m+2)\,\Upsilon_*\!\left(\frac{2H}{m+2}\right),
\]
where the sum runs over the gaps of both covers.
\end{lemma}
\begin{proof}
\step{Covers.}
The proof of Lemma~\ref{lem:cover} shows that each cover has the form
$F(x)=\sum_jw_jk(z_j-x)$ with $w_j\ge0$, that $F\ge c$ on $[A,B]$, and that
$D\sum_jw_j=\int F$, the two areas summing to at most $(2D/r)(r+\rho e)$.
Recall $k(z-x)=0$ when $|x-z|\ge a$, and $k(z-x)=pe^{x-z}-q$ when
$z-a\le x\le z$. Fix one cover and one gap $(y,y')$. No center lies in
$(y,y')$: centers in $[A,B]$ are split points, and the other centers lie
outside $[A,B]\supseteq(y,y')$.

\step{No gap of length $2a$ or more.}
If $y'-y\ge2a$, the point $x=y+a$ lies in $[A,B]$ and every center
satisfies $|x-z|\ge a$, so $F(x)=0<c$, a contradiction.

\step{One test point per wide gap.}
Let $h=y'-y\in(a,2a)$ and $x_h=y+a\in(y,y')\subseteq[A,B]$. A center with
$k(z-x_h)>0$ satisfies $|z-x_h|<a$; as $(x_h-a,x_h]\subset(y,y')$, it lies
in the window $[y',y+2a)$. There $z-a<x_h\le z$, and since
$x_h-z\le a-h$,
\[
 k(z-x_h)=pe^{x_h-z}-q\le pe^{a-h}-q=pRe^{-h}-q=\frac{D}{\Upsilon(h)}.
\]
Windows of distinct wide gaps of the same cover are disjoint: if
$(y_1,y_1')$ precedes $(y_2,y_2')$, then
$y_2'>y_2+a\ge y_1'+a>y_1+2a$. Hence every center satisfies
$\sum_{h>a}\Upsilon(h)k(z_j-x_h)\le D$, the sum running over the wide gaps of
its cover. Multiplying by $w_j$ and summing over $j$,
\[
 \int F=D\sum_jw_j\ge\sum_{h>a}\Upsilon(h)F(x_h)\ge c\sum_{h>a}\Upsilon(h).
\]
Adding the two covers proves the first inequality.

\step{Convexification.}
By Lemma~\ref{lem:upsilon}, $\Upsilon\ge\Upsilon_*$ on the wide gaps and
$\Upsilon_*=0$ on the others, so the sum is at least
$\sum_{\rm gaps}\Upsilon_*(h)$. As in Lemma~\ref{lem:cover}, the two covers
have at most $m+2$ gaps in total, of total length $2H$. If there are $g$
gaps, Jensen's inequality gives at least $g\Upsilon_*(2H/g)$, with
$2H/g<2a$. Since $\Upsilon_*$ is convex with $\Upsilon_*(0)=0$,
$\Upsilon_*(h)/h$ is nondecreasing, so
$g\Upsilon_*(2H/g)=2H\,\Upsilon_*(2H/g)/(2H/g)$ does not increase when $g$
is replaced by $m+2\ge g$.
\end{proof}

For each $\epsilon>0$ let $\hat b_\epsilon\in(a,2a)$ be the unique root of
$\Upsilon_*(b)=(1+\epsilon)b$, which exists by Lemma~\ref{lem:upsilon}.
Since $\Upsilon(h_\eta)/h_\eta=\varkappa_\eta\zeta_\eta/(a+\zeta_\eta)=1+\epsilon_\eta^*$,
\[
 \hat b_\epsilon=b_\epsilon\quad(\epsilon\ge\epsilon_\eta^*),\qquad
 \hat b_\epsilon=\frac{a\varkappa_\eta}{\varkappa_\eta-1-\epsilon}\in(a,h_\eta)
 \quad(0<\epsilon<\epsilon_\eta^*).
\]
Indeed, for $\epsilon\ge\epsilon_\eta^*$ the root lies in $[h_\eta,2a)$,
where $\Upsilon_*(b)=(1+\epsilon)b$ reads $\Gamma(b)=D/(1+\epsilon)$; otherwise
it lies on the linear piece. Also $\epsilon_\eta^*>0$, because
$\Upsilon(h)/h>\Upsilon(a)/a=1$ for $h>a$. In particular
$\varkappa_\eta=(1+\epsilon_\eta^*)h_\eta/\zeta_\eta>1+\epsilon$ in the second case.

\begin{proof}[Proof of Theorem~\ref{thm:general-fixed}]
Fix $\epsilon>0$ and $0<\kappa<1/2$, and use the bands of
Proposition~\ref{prop:bayes}. As in the proof of
Theorem~\ref{thm:universal}, for sufficiently small $r$ an attained
optimizer at $m=m_\epsilon$ has error $e\le(1+\epsilon)e_B=O_\eta(rL)$, so
$c>0$ eventually and $c\to1$. Lemma~\ref{lem:point} gives
\[
 \frac{2D(r+\rho e)}{rL}\ge c\,M_r\,\Upsilon_*\!\left(\frac{2(1-2\kappa)}{M_r}\right),
 \qquad M_r=\frac{m_\epsilon+2}L,
\]
and in particular $2(1-2\kappa)/M_r<2a$. By Proposition~\ref{prop:bayes} the
left side has limsup at most $2(1+\epsilon)$. Let
$M=\liminf_{r\downarrow0}m_\epsilon/L$, finite by
Proposition~\ref{prop:fixed-tol-upper}, and fix a sequence $r_k\downarrow0$
along which $M_r\to M$; neither depends on $\kappa$. Then
$M\ge(1-2\kappa)/a>0$. If $2(1-2\kappa)/M=2a$, the right side tends to
infinity along $r_k$ by Lemma~\ref{lem:upsilon}, which is impossible;
hence $2(1-2\kappa)/M<2a$, and continuity of $\Upsilon_*$ gives
\[
 M\,\Upsilon_*\!\left(\frac{2(1-2\kappa)}{M}\right)\le2(1+\epsilon)
 \qquad\text{for every }\kappa\in(0,1/2).
\]
Letting $\kappa\downarrow0$ excludes $2/M\ge2a$ (the left side would be
unbounded) and then yields $\Upsilon_*(b)/b\le1+\epsilon$ for $b=2/M$. By
Lemma~\ref{lem:upsilon} and the definition of $\hat b_\epsilon$, $b\le\hat b_\epsilon$,
that is,
\[
 \liminf_{r\downarrow0}\frac{m_\epsilon}L\ge\frac2{\hat b_\epsilon}.
\]
For $0<\epsilon<\epsilon_\eta^*$ this is (ii). For $\epsilon\ge\epsilon_\eta^*$
it reads $2/b_\epsilon$, and Proposition~\ref{prop:fixed-tol-upper} supplies
the matching limsup, proving (i).
\end{proof}

\begin{remark}
Combining with Propositions~\ref{prop:floor} and~\ref{prop:sandwich}, for
every fixed $\epsilon>0$
\[
 \max\left\{\frac2{\hat b_\epsilon},\frac2{a+z_\epsilon}\right\}
 \le\liminf_{r\downarrow0}\frac{m_\epsilon}L
 \le\limsup_{r\downarrow0}\frac{m_\epsilon}L\le\frac2{b_\epsilon},
\]
and $2/\hat b_\epsilon>1/a$. The certificate gives no credit to gaps of
length at most $a$, and this is the source of the remaining gap for
$\epsilon<\epsilon_\eta^*$: if every such gap could be credited with
$a+\Upsilon'(a)(h-a)$, the same proof, with $\Upsilon_*$ replaced by the
convex function equal to this line on $[0,a]$ and to $\Upsilon$ on
$[a,2a)$, would give $2/b_\epsilon$ for every $\epsilon>0$. No such
certificate is claimed here. For $\eta=0.3$ and $\epsilon=1/4$ the proved
interval is approximately $[1.77,1.83]$, compared with the lower value
$1.22$ of \eqref{eq:frontier}.
\end{remark}

\begin{corollary}[Large-tolerance outer endpoint]\label{cor:endpoint}
\[
 \boxed{
 \lim_{\epsilon\to\infty}\liminf_{r\downarrow0}\frac{m_\epsilon}L
 =\lim_{\epsilon\to\infty}\limsup_{r\downarrow0}\frac{m_\epsilon}L
 =\frac1a.}
\]
\end{corollary}
\begin{proof}
Since $b_\epsilon\uparrow2a$ as $\epsilon\to\infty$, \eqref{eq:frontier} gives the claim.
\end{proof}
The competitive factor is fixed before the rare-switching limit. This
does not allow a diverging diagonal $\epsilon(r)$ or imply a bounded
competitive ratio at coefficient exactly $1/a$.

\begin{proposition}\label{prop:compet}
(i) If a device sequence satisfies $\limsup m(r)/L<1/a$, then $e/e_B\to\infty$. (ii) For every budget coefficient $M>1/a$ there is a causal counter with $m\le ML$ eventually whose competitive ratio $e/e_B$ has finite limsup.
\end{proposition}
\begin{proof}
If a device sequence satisfies
$\limsup m(r)/L<1/a$, choose $M<1/a$ with $m(r)\le ML$ eventually.
The reset bound gives $r+\rho e\ge \xi r^{aM}$ for some $\xi>0$; subtracting
$r=o(r^{aM})$ and dividing by $e_B\sim rL/D$ proves $e/e_B\to\infty$.
Conversely, every budget coefficient $M>1/a$ permits a causal counter
with finite limsup competitive ratio: choose $b\in(a,2a)$ with
$2/b<M$ when $M\le2/a$, or use the unmodified counter when $M>2/a$.
\end{proof}
The endpoint $M=1/a$ is not decided by these statements.

\begin{lemma}\label{lem:convex}
For $\chi=1/b\in(1/(2a),1/a]$, put $z=pRe^{-1/\chi}$ and
\[
 J(\chi)=\frac{\chi}{pRe^{-1/\chi}-q}.
\]
Then
\[
 J''(\chi)=\frac{z(z+q)}{\chi^3(z-q)^3}>0.
\]
\end{lemma}
\begin{proof}
Direct differentiation.
\end{proof}
\begin{remark}[A scalar averaging limitation]
Thus any budget calculation averaging costs as $\chi_i$ and $J(\chi_i)$
satisfies $\sum_iw_iJ(\chi_i)\ge J(\sum_iw_i \chi_i)$. This does not prove
that an arbitrary state-dependent counter has those averaged costs;
nor does comparison of upper bounds establish optimal actual risk.
\end{remark}

\section{Sharp passage time for an inhomogeneous observation-driven arm}
\label{sec:arm}
This is a dynamical theorem for a specified class of controller arms.
The stationary bridge for the sign-decoded counter class is proved in Section~\ref{sec:sign-counters}; a reduction of general controller graphs remains open.

\begin{theorem}[Passage time of an inhomogeneous arm]\label{thm:arm}
Fix $p>q>0$, $p+q=1$, $R=p/q$ and $a=\log R$. For each $n$, choose
outward acceptances $u_0,\ldots,u_{n-1}$ and inward acceptances
$v_1,\ldots,v_n$, all in $(0,1]$. Under the old hidden
sign the device on $0,\ldots,n$ moves outward with probability $pu_i$
and inward with probability $qv_i$, with unused probability holding
and endpoints reflecting. Its stationary endpoint ratio is
\[
 \frac{\pi_{\rm old}(n)}{\pi_{\rm old}(0)}
 =\prod_{i=1}^n\frac{pu_{i-1}}{qv_i}=e^{\Xi_n}.
\]
Under the opposite sign, the same kernel moves inward with probability
$pv_i$ and outward with probability $qu_i$. Let $T_n$ be its mean time
from $n$ to first hitting $0$, with $n$ reflecting. If $\Xi_n/n\to b\in\mathbb R$,
then, for $b<2a$,
\begin{equation}\label{eq:passage}
 \liminf_{n\to\infty}\frac{T_n}n
 \ge\frac1{pR e^{-b}-q}.
\end{equation}
For $b\ge2a$, $T_n/n\to\infty$. For every $b\in[a,2a)$ the bound
is attained asymptotically by $u_i=1$, $v_i=R e^{-b}$.
All probabilities may depend on $n$ and approach zero; no uniform
positive lower bound is imposed. Time is counted in observation updates.
\end{theorem}

\begin{proof}
Write $t_i$ for the opposite-sign mean hitting time of zero, $t_0=0$,
and $d_i=t_i-t_{i-1}$. Finite positive inward probabilities ensure finite
hitting times. First-step conditioning gives
\[
 pv_i d_i-qu_i d_{i+1}=1\quad(i<n),\qquad pv_n d_n=1.
\]
Back substitution and summing the $d_i$ yield the exact expansion
\begin{equation}\label{eq:interval}
 T_n=\sum_{1\le i\le j\le n}
 \frac{q^{j-i}}{p^{j-i+1}}
 \frac{\prod_{\ell=i}^{j-1}u_\ell}{\prod_{\ell=i}^{j}v_\ell}.
\end{equation}
Put $\beta_i=a+\log u_{i-1}-\log v_i$, so $\Xi_n=\sum_i\beta_i$.
An interval of length $k=j-i+1$ contributes exactly
\[
 \frac1p\frac{\exp\{\sum_{\ell=i}^{j}\beta_\ell-a(2k-1)\}}{u_{i-1}}
 \ge\frac1p\exp\left\{\sum_{\ell=i}^{j}\beta_\ell-a(2k-1)\right\}.
\]
The length-one summands in \eqref{eq:interval} give
$T_n\ge1/(pv_i)$ for every $i$. Hence
\[
 M_n:=\max_i(\beta_i)_+
 \le\max\{0,a+\log(pT_n)\}.
\]
Among all length-$k$ intervals, each index occurs at most $k$ times;
the total omitted multiplicity is $k(k-1)$. Negative $\beta_i$ only
improve the lower bound, so
\[
 \sum_{i=1}^{n-k+1}\sum_{\ell=i}^{i+k-1}\beta_\ell
 \ge k\Xi_n-k(k-1)M_n.
\]
Jensen's inequality, separately at each length, therefore gives for $K\le n$
\begin{equation}\label{eq:jensen}
 T_n\ge\sum_{k=1}^K\frac{n-k+1}{p}
 \exp\left\{-a(2k-1)+\frac{k\Xi_n-k(k-1)M_n}{n-k+1}\right\}.
\end{equation}
If $\liminf T_n/n=\infty$ there is nothing to prove. Otherwise choose
a subsequence attaining its finite liminf, with $T_n\le Cn$. On it
$M_n=O(\log n)$. For every fixed $K$, divide
\eqref{eq:jensen} by $n$ and take this subsequence limit:
\[
 \liminf\frac{T_n}n\ge\frac1p\sum_{k=1}^K e^{kb-a(2k-1)}.
\]
Only now let $K\to\infty$. For $b\ge2a$ the sum diverges, ruling out
a finite liminf. For $b<2a$ its value is
\[
 \frac{e^{b-a}}{p(1-e^{b-2a})}=\frac1{pR e^{-b}-q},
\]
proving \eqref{eq:passage}. For sharpness, let
$\lambda=R e^{-b}\in(q/p,1]$ and $g=p\lambda-q>0$. The same recurrence gives
\[
 T_n=\frac ng-\frac q{g^2}\left[1-\left(\frac q{p\lambda}\right)^n\right],
 \qquad \Xi_n=nb.
\]
Its bounded correction proves the asserted sharpness.
\end{proof}

The endpoint theorem alone does not identify stationary error. The next section controls geometric interruption, and Section~\ref{sec:sign-counters} supplies the barrier and switching-law bridge for the prescribed counter class. General controller graphs and jumps remain outside that reduction.

\section{Geometric interruption and stationary wrong-arm occupation}
\label{sec:occupation}
The passage theorem also gives a lower bound when another hidden switch may interrupt recovery. We retain the actual conditional switch-time state distribution.

\paragraph{Geometrically discounted passage.}
Use the opposite-sign arm kernel of the preceding section. Write $\tau_0$
for its first hitting time of zero, and, for $0<r<1$, put $\omega=1-r$ and
\[
 \mathcal D_i^{(r)}=\mathbb E_i\sum_{t=0}^{\tau_0-1}\omega^t,
 \qquad T_i=\mathbb E_i\tau_0.
\]
Here $\omega$ is a geometric survival probability, distinct from the
switching-correlation parameter $\rho=1-2r$.
\begin{lemma}\label{lem:discount}
With this notation,
\begin{equation}\label{eq:discount}
 \frac{T_n}{1-r+rT_n}\le \mathcal D_n^{(r)}\le T_n.
\end{equation}
\end{lemma}
\begin{proof}
Indeed, skip-free paths from $j>i$ must hit $i$ before zero. If $\sigma_i$
is that hitting time, the strong Markov property gives
\[
 \mathcal D_j^{(r)}-\mathcal D_i^{(r)}
 =(1-\mathbb E_j\omega^{\sigma_i})(r^{-1}-\mathcal D_i^{(r)})\ge0.
\]
For the substochastic kernel $P$ on $1,\ldots,n$, its fundamental matrix
$(I-P)^{-1}$ is entrywise nonnegative. The recursions imply
\[
 (I-P)T=\mathbf1,\qquad
 (I-P)\mathcal D^{(r)}=\omega^{-1}(\mathbf1-r\mathcal D^{(r)}).
\]
Since $\mathcal D_i^{(r)}\le \mathcal D_n^{(r)}$, multiplication by that fundamental matrix
yields $\mathcal D_n^{(r)}\ge\omega^{-1}(1-r\mathcal D_n^{(r)})T_n$, which rearranges to
\eqref{eq:discount}. The upper bound is pathwise. No second moment,
mixing-time estimate or lower bound on acceptance probabilities is used.
\end{proof}

\begin{corollary}\label{cor:discount-limit}
If $n\to\infty$, $rn\to0$ and $\Xi_n/n\to b<2a$, then
\begin{equation}\label{eq:discount-limit}
 \liminf\frac{\mathcal D_n^{(r)}}n\ge\frac1{pR e^{-b}-q}.
\end{equation}
For $b\ge2a$, $\mathcal D_n^{(r)}/n\to\infty$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:arm} bounds $T_n/n$ from below and Lemma~\ref{lem:discount} compares $\mathcal D_n^{(r)}$ with $T_n$. To justify both assertions even
when $rT_n$ is large, fix any finite lower bound $T_n/n\ge \xi$ eventually.
The increasing function $x\mapsto x/(1-r+rx)$ gives
$\mathcal D_n^{(r)}/n\ge \xi/(1-r+rn\xi)\to \xi$. Only afterwards let $\xi$ approach the
passage lower bound, or tend to infinity. Thus rare trapping does not
invalidate this lower bound through geometric truncation.
\end{proof}

\paragraph{An exact stationary identity.}
Return to the original symmetric switching model, with update kernels
$K_s$, $s\in\{+,-\}$. For any stationary joint law let $\mu_s$ be the
conditional law of the post-observation device state given hidden sign $s$.
Fix a stationary MAP decoder, breaking ties deterministically, and let $f_s$ indicate states decoded as $-s$.
\begin{proposition}\label{prop:last-switch}
For every stationary joint law, the actual error of this decoder satisfies the convergent exact identity
\begin{equation}\label{eq:stationary}
 e=\frac r2\sum_{s=\pm}\sum_{k\ge0}(1-r)^k\mu_{-s}K_s^{k+1}f_s.
\end{equation}
\end{proposition}
\begin{proof}
The switch coin is independent of the preceding device state. Therefore
\[
 \mu_s=(1-r)\mu_sK_s+r\mu_{-s}K_s,
 \qquad
 \mu_s=r\mu_{-s}K_s[I-(1-r)K_s]^{-1}.
\]
These formulas hold separately for each stationary recurrent mixture;
irreducibility of the controller is unnecessary.
The identity for $e$ is a last-switch decomposition with the actual conditional initial
laws, rather than equilibrium initial laws.
\end{proof}

\begin{proposition}\label{prop:occupation}
Suppose, for sign $s$, the kernel $K_s$ has a wrong-decision arm
$1,\ldots,N_s$, with skip-free transitions, holding and reflection at
$N_s$ until hitting the boundary $0$. Every state of this arm is decoded
as $-s$. Let $w_s=\mu_{-s}(\{n_s,\ldots,N_s\})$ for some $n_s\ge1$,
and let $\mathcal D_{s,n_s}^{(r)}$ be the discounted time to zero starting at $n_s$
under that kernel. Then
\begin{equation}\label{eq:occupation}
 e\ge\frac{r}{2(1-r)}
 \sum_{s=\pm}w_s\bigl(\mathcal D_{s,n_s}^{(r)}-1\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Monotonicity of hitting times along the arm and \eqref{eq:stationary} reduce the claim to a single start.
For a start at $j\ge n_s$, the contribution before its first hit is
$\mathbb E_j\sum_{t=1}^{\tau_0-1}(1-r)^{t-1}
=(\mathcal D_{s,j}^{(r)}-1)/(1-r)$. All later errors and all other starts have
nonnegative contributions, proving the inequality.
\end{proof}
To combine it directly
with \eqref{eq:discount-limit}, take $n_s=N_s$. A reflected truncation
at an interior threshold needs a separate discounted comparison; none is
assumed here.

The occupation bound retains the actual switch-time weights. Section~\ref{sec:sign-counters} derives useful weights by stationary tail flow for the specified counter class. No corresponding reduction for arbitrary controller graphs is assumed.

\section{Sharp tradeoff within symmetric sign-decoded birth--death counters}
\label{sec:sign-counters}
This section closes the stationary barrier and initial-law bridge for a
specified recursive architecture. It does not reduce arbitrary controllers
to that architecture. In particular the prescribed sign decoder need not
be the actual MAP decoder of an inhomogeneous device.

Fix $p>q>0$, $p+q=1$, $a=\log(p/q)$ and $L=\log(1/r)$, with
$0<r<1/2$. On $-n,\ldots,n$, the plus-sign kernel moves from $i>0$
outward with probability $pu_i$ when $i<n$, and inward with probability $qv_i$,
reflecting at $n$. On $i<0$ these probabilities are respectively $qu_{|i|}$
away from zero and $pv_{|i|}$ towards zero. From zero the probabilities
of moving to $+1,-1$ are $pu_0,qu_0$. All remaining probability holds;
$u_0,\ldots,u_{n-1},v_1,\ldots,v_n\in(0,1]$. The minus kernel is
the reflection of the plus kernel. All parameters can depend on $r$.
Decode nonzero states by their sign and break the zero tie towards plus.
Let $E_r$ be this decoder's stationary error, after the current update.

\begin{theorem}[Sharp tradeoff for sign-decoded counters]\label{thm:sharp}
If $n/L\to \chi\in(1/(2a),1/a]$, then
\begin{equation}\label{eq:sharp}
 \liminf_{r\downarrow0}\frac{E_r}{rL}
 \ge J(\chi):=\frac{\chi}{p(p/q)e^{-1/\chi}-q}.
\end{equation}
The constant is attained by the constant-acceptance counters already
constructed, with $b=1/\chi$ and $v_i=(p/q)e^{-b}$, $u_i=1$.
If $n/L\to \chi\le1/(2a)$, then $E_r/(rL)\to\infty$.
Thus this architecture has sharp competitive factor $D J(\chi)$ for
$\chi\in(1/(2a),1/a]$, where $e_B\sim rL/D$. This is a restricted optimum,
not the all-controller fixed-tolerance theorem.
Here $r\downarrow0$ may be taken along any sequence $r_k\downarrow0$ with
$n/L\to\chi$ along it; the proof uses only such a sequence.
\end{theorem}

\begin{proof}
\step{Stationary order and the barrier.}
The finite joint chain is irreducible and aperiodic; all acceptances are
positive and endpoints have positive holding. Write $\mu_i$ for the
conditional device mass given hidden plus. Reflection gives the
minus-conditional mass $\mu_{-i}$, and
\[
 E_r=\sum_{i<0}\mu_i+\mu_0/2,\qquad
 \nu_i=(1-r)\mu_i+r\mu_{-i}.
\]
Both kernels preserve stochastic order on the line: the adjacent
up/down probabilities have sum at most $p+q=1$, including the two
edges incident to zero. Moreover $K_+$ stochastically dominates $K_-$
from each common starting state. Starting the two conditional laws
equally, their update preserves their stochastic ordering, since their
pre-update difference is $(1-2r)$ times the preceding difference.
Convergence to the unique stationary joint law therefore proves
$\mu_+\succeq_{\rm st}\mu_-$. This is tail ordering, not pointwise
posterior ordering or sign-MAP alignment.

Across the edge $(j-1,j)$, stationary tail balance yields
\[
 pu_{j-1}\nu_{j-1}-qv_j\nu_j
 =r\sum_{k=j}^n(\mu_k-\mu_{-k})\ge0.
\]
Set $\Xi_i=\sum_{j=1}^i\log[pu_{j-1}/(qv_j)]$. It follows that
$\nu_i\le\nu_0e^{\Xi_i}$ and $\nu_0=\mu_0\le2E_r$.
Fix $\delta\in(0,1)$. On a subsequence with $E_r=O(rL)$ and $n=O(L)$,
let $k$ be the first positive index whose cumulative $\mu$ mass is at
least $\delta$. Such $k$ exists eventually. Some $i\le k$ has
$\mu_i\ge\delta/n$, while
\[
 w:=\sum_{j=i}^n\mu_j\ge1-2E_r-\delta,\qquad
 \Xi_i\ge\log\frac{(1-r)\delta}{2nE_r}\ge L-O(\log L).
\]
Thus the large barrier occurs before almost all the actual switch-time
mass, without assuming endpoint concentration.

\step{Interior truncation and passage.}
Under the new minus sign, let $\mathcal D_j$ be the discounted hitting time of
zero in the full positive arm, and $\mathcal D_i^{\rm ref},T_i^{\rm ref}$ the
discounted and ordinary times when the arm is instead reflected at $i$.
Monotonicity gives $\mathcal D_{i+1}\ge \mathcal D_i$. Restricting the full discounted
equations to $1,\ldots,i$ leaves at its last coordinate the extra
nonnegative term $(1-r)qu_i(\mathcal D_{i+1}-\mathcal D_i)$ on the right side of the
reflected resolvent equation. Its inverse is nonnegative, so
$\mathcal D_i\ge \mathcal D_i^{\rm ref}$. For $i=n$ the quantities coincide.
The previous occupation inequality, valid also for a fixed decoder, gives
\[
 E_r\ge\frac{rw}{1-r}(\mathcal D_i-1),\qquad
 \mathcal D_i^{\rm ref}\ge\frac{T_i^{\rm ref}}{1-r+rT_i^{\rm ref}}.
\]
Hence $\mathcal D_i^{\rm ref}=O(L)$ and, by rearranging the latter inequality,
$T_i^{\rm ref}\le(1-r)\mathcal D_i^{\rm ref}/(1-r\mathcal D_i^{\rm ref})=O(L)$.

Let $\beta_j=\log[pu_{j-1}/(qv_j)]$. The previous interval expansion
gives $\max_{j\le i}(\beta_j)_+=O(\log L)$ and
\[
 \frac{T_i^{\rm ref}}i\ge\frac1p\exp(\Xi_i/i-a).
\]
Together with $\Xi_i\ge L-O(\log L)$ this first implies
$i\ge C L/\log L$ for some $C>0$, and then rules out $i/L\to0$:
the lower bound for $T_i^{\rm ref}/L$ would diverge. On any subsequence
attaining a finite error liminf, pass further to
$i/L\to s\in(0,\chi]$, $\Xi_i/i\to b$; the displayed bound ensures $b$
is bounded, and $b\ge1/s$. The sharp arm passage theorem rules out
$b\ge2a$ and gives
\[
 \liminf\frac{E_r}{rL}
 \ge(1-\delta)\frac{s}{p(p/q)e^{-b}-q}
 \ge(1-\delta)J(s).
\]
Here $rT_i^{\rm ref}\to0$ follows from the proved $O(L)$ bound, rather
than being assumed. On $(1/(2a),1/a]$, $J$ is strictly decreasing:
the earlier convexity formula gives $J''>0$ and
$J'(1/a)=(p-q-pa)/(p-q)^2<0$. Thus $J(s)\ge J(\chi)$.
Let $\delta\downarrow0$ after the rare-switching limit to obtain
\eqref{eq:sharp}. If $\chi\le1/(2a)$, the forced relations
$s\le \chi$ and $b\ge1/s\ge2a$ contradict finite error liminf.
The earlier constant-profile upper bound is exactly $J(\chi)$, proving
attainment. None of these arguments upgrades sign-decoded error to the
smaller MAP error when the two decoders disagree, or treats jumps and
general controller graphs.
\end{proof}

\begin{corollary}[Restricted fixed-tolerance state frontier]\label{cor:bd}
Let $m^{\rm BD}_\epsilon(r)$ be the least cardinality among precisely these
positive-acceptance, symmetric sign-decoded counters whose error is at
most $(1+\epsilon)e_B$. For every fixed $\epsilon>0$,
\[
 \lim_{r\downarrow0}\frac{m^{\rm BD}_\epsilon(r)}L=\frac2{b_\epsilon},
 \qquad b_\epsilon(p(p/q)e^{-b_\epsilon}-q)=\frac D{1+\epsilon}.
\]
\end{corollary}
\begin{proof}
The earlier strict-slack construction gives the limsup; it belongs to this
class with $u_i=1$ and $v_i=\lambda$, and its fair tie at zero has the same
stationary error $\sum_{i<0}\mu_i+\mu_0/2$ as the plus tie, by symmetry. For any smaller
subsequential cardinality coefficient, the theorem either forces infinite
competitive error or a factor $D J(\chi)>1+\epsilon$, since $J$ is strictly
decreasing and $\chi<b_\epsilon^{-1}$. This contradicts feasibility and
proves the liminf. No inner limit for unrestricted controllers is inferred.
\end{proof}

\section{Scope and open questions}
The general fixed-tolerance MAP frontier is identified for $\epsilon\ge\epsilon_\eta^*$ (Theorem~\ref{thm:general-fixed}) and remains open for $0<\epsilon<\epsilon_\eta^*$. The sign-decoded counter theorem concerns the prescribed sign decoder and nearest-neighbor architecture. None of the theorems is uniform as the observation channel becomes uninformative. State cardinality is not memory entropy or thermodynamic work. Classical Bayes and static finite-memory results are credited above.

\begin{numremark}[Numerical evidence on the open frontier; not used in any proof]\label{rem:numerics}
The following study was carried out before Theorem~\ref{thm:general-fixed}
was proved, when only the bounds of Proposition~\ref{prop:sandwich} were
available; for $\epsilon\ge\epsilon_\eta^*$ its conclusion is now a theorem.
It suggests that the upper value $2/b_\epsilon$ is the sharp one also for
$\epsilon<\epsilon_\eta^*$. First, for
$\eta\in\{0.1,0.2,0.3\}$, $r\in\{10^{-2},10^{-3},10^{-4}\}$ and $2\le m\le8$,
multistart local optimization over all randomized $m$-state kernels with MAP
decoding found no controller better than the best nearest-neighbour chain
with MAP decoding, except in two near-Bayes cases ($\eta=0.1$,
$r=10^{-2}$, $m=7,8$, excess below $0.3\%$), where a deterministic automaton
with two-step jumps was better by less than $0.1\%$ of $e_B$. Second, for
$\eta=0.3$ and $\epsilon\in\{1/4,1\}$, the discrete slopes
$2/(L_\epsilon(m+2)-L_\epsilon(m))$, where $L_\epsilon(m)$ is the value of
$\log(1/r)$ at which the best $m$-state chain has error exactly
$(1+\epsilon)e_B$, stabilize near $2/b_\epsilon$ (about $1.83$ and $1.49$)
for $7\le m\le13$, as do those of the symmetric sign-decoded counters of
Section~\ref{sec:sign-counters}, whose limit is proved in
Corollary~\ref{cor:bd}. Both are well above the lower value $\max\{1/a,2/(a+z_\epsilon)\}$ (about $1.22$
and $1.18$). Here $\epsilon_{0.3}^*\approx0.53$, so the value $2/b_1\approx1.49$
is now proved for all controllers, while for $\epsilon=1/4$
Theorem~\ref{thm:general-fixed} gives the lower value $2/\hat b_{1/4}\approx1.77$.
These computations are local optimizations at moderate $m$ and $r$; they
neither certify global optima nor reach the asymptotic regime, and they do
not settle the open question.
\end{numremark}

\section*{AI assistance disclosure}
OpenAI GPT-5.6 Sol, accessed through ChatGPT and Codex, was used to develop
and audit the proofs and for drafting. Anthropic Claude Opus 5.5, used
through Claude Code, was used for editing, an independent line-by-line check
of the proofs, and the numerical study reported in
Remark~\ref{rem:numerics}. Anthropic Claude Opus 5.5 (Claude Code) produced
the point-certificate argument, namely Theorem~\ref{thm:general-fixed},
Lemmas~\ref{lem:upsilon} and~\ref{lem:point}, and the remark following
them. The author reviewed and takes responsibility for
every statement and proof. AI systems are not authors of this work, and the
work has not been peer reviewed.

\appendix
\section{Classical bounds and model translations}
\label{app:classical}
\subsection{The inherited converse follows from Hellman--Cover}
Recall $\rho=1-2r$, the switching-correlation parameter.
The classical theorem of Hellman and Cover~\cite{HC1970}
allows homogeneous randomized automata. Its Theorem 2 bounds likelihood-ratio spread; Theorem 3, equation (33), gives the equal-prior error bound
\[
P_{\rm error}\ge(1+\gamma^{(m-1)/2})^{-1}.
\]
For iid BSC signals under a fixed binary hypothesis, $\gamma=R^2$. The following reduction applies that established bound without replacing a changing signal by a static one without justification.

\begin{proposition}\label{prop:HCreset}
Every stationary device with at most $m$ states and stationary error $e$ (including every stationary mixture) satisfies $r+\rho e\ge(1+R^{m-1})^{-1}$.
\end{proposition}
\begin{proof}
For any chosen physical stationary device law, let
\[
\pi_s(y)=\Pr(Y_t=y\mid S_t=s),\qquad
f_s(y)=\Pr(Y_{t-1}=y\mid S_t=s),\qquad
\mu=(\pi_0+\pi_1)/2,
\]
and let $Q_s$ be its observation-averaged memory transition matrix conditional on the new hidden state $s$. The stationary hidden chain is symmetric, so
\[
\pi_s=f_sQ_s,\qquad
f_s=(1-r)\pi_s+r\pi_{1-s}
=2r\mu+\rho f_sQ_s.
\]
In a static testing experiment with iid BSC signals, use the homogeneous randomized update
\[
K'(z\mid y,o)=2r\mu(z)+\rho K(z\mid y,o).
\]
The vector $\mu$ is a fixed kernel parameter, not a hypothesis-dependent initialization or an online side channel. Its conditional transition matrix resets to $\mu$ with probability $2r$, and hence contracts total variation by at most $\rho<1$. It has the unique stationary law $f_s$, reached from any fixed initial state independently of the hypothesis. Hellman--Cover therefore implies
\[
\frac12\sum_y\min\{f_0(y),f_1(y)\}
\ge\frac1{1+R^{m-1}}.
\]
Because $f_0-f_1=\rho(\pi_0-\pi_1)$, the error on the left is exactly $r+\rho e$. This proves the inherited switching bound for each stationary mixture, including reducible original kernels and zero transition probabilities. This is a corollary of Hellman--Cover. The posterior-covering penalty additionally charges gaps in likelihood confidence.
\end{proof}

\subsection{A fixed-parameter geometric-horizon equivalence}
We record a fixed-parameter equivalence for the same memory kernels, independent private randomization, and terminal decisions based only on the current memory state.

Fix $r,\eta,m$. Initialize the hidden state fairly and the memory independently, and take an independent geometric decision time $N$ with $\Pr(N=n)=h(1-h)^n$ for $n\ge0$. For a kernel $K$, write $P_K$ for the physical joint transition matrix and
\[
f_h=h\sum_{n\ge0}(1-h)^n\nu_0P_K^n,
\qquad f_h=h\nu_0+(1-h)f_hP_K.
\]
Let $E_m(h)$ minimize the terminal MAP error $\Phi(f_h)=\sum_y\min\{f_h(0,y),f_h(1,y)\}$ over the same kernels and allowed independent initial memory laws. The decision rule cannot use $N$ as an additional uncounted state. \begin{proposition}\label{prop:horizon}
For fixed $r,\eta,m$, $\lim_{h\downarrow0}E_m(h)=e_m(r,\eta)$.
\end{proposition}
\begin{proof}

For the lower inequality, take approximate minimizing kernels and occupations along a sequence $h\downarrow0$. Compactness gives a convergent subsequence $(K,f_h)\to(K_*,f_*)$. The occupation identity implies $f_*P_{K_*}=f_*$, and continuity of $\Phi$ gives a limiting error at least $e_m$.

For the reverse inequality, choose an attained stationary optimum. Concavity of $\Phi$ permits a recurrent component with error no larger than the stationary mixture. Full support of the switching and observation probabilities makes every recurrent joint class a product $\{0,1\}\times C$ with a recurrent memory class $C$. Initialize a fixed memory state in $C$, independently of the fair hidden state. The finite irreducible joint class has a unique stationary law, and its Abel occupation limit is that law even when the class is periodic. This supplies terminal errors converging to the chosen optimal stationary error.

\end{proof}
\begin{remark}
The proof fixes $r,\eta,m$ before sending $h\downarrow0$. It gives no convergence rate uniform in controllers with tiny transition probabilities or in the regime $r\downarrow0$, $m\asymp\log(1/r)$. Consequently a uniform growing-cardinality implication would require a separate argument.
\end{remark}

\end{document}